\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Uniqueness of snowflake exponents for embeddings between Lp spaces}}
\title{Uniqueness of snowflake exponents\\for embeddings between $L_p$ spaces}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
Let $2<q\le p<\infty$. We prove that the $\alpha$-snowflake of
$\ell_q$ admits no bi-Lipschitz embedding into any real $L_p$ space
when $0<\alpha<q/p$. Together with the known maximum exponent for
$L_q$ into $L_p$, this establishes uniqueness of the exponent $q/p$.
In particular, for $p>2$ neither $\ell_p$ nor $L_p$ contains a
bi-Lipschitz copy of any of its strict snowflakes. When $q=p$ we
give a polynomial distortion lower bound on finite grids. The proof combines a directional average
on a discrete torus with the Mazur map. In the unequal-exponent case
a second average over sparse random half-turns controls the radius of
the map to which the torus estimate is applied.
\end{abstract}

\section{Introduction}

For $0<\alpha\le1$, the $\alpha$-snowflake of a metric space $(M,d)$
is $(M,d^\alpha)$. We call it strict if $\alpha<1$.
All normed spaces in our statements are real. We use $L_s$ without a specified measure for
$L_s(\R)$ with Lebesgue measure.

Naor \cite[Question~36]{N} and Eskenazis \cite[Question~1]{E} ask
whether some infinite-dimensional Banach space fails to contain
a bi-Lipschitz copy of one of its strict snowflakes. We answer this
affirmatively, for example with $\ell_4$ and $\alpha=1/2$.
Naor and Schechtman \cite[Question~1.9]{NS} ask whether an embedding
of the $\alpha$-snowflake of $L_q$ into $L_p$ for $2<q\le p<\infty$
and $0<\alpha<1$ forces $\alpha=q/p$. We prove the necessary lower bound on the exponent.

\begin{theorem}\label{main}
Let $2<q\le p<\infty$ and $0<\alpha<q/p$. Then the $\alpha$-snowflake
of $\ell_q$ does not embed bi-Lipschitzly into $L_p(\Omega,\mu;\R)$
for any measure space $(\Omega,\mu)$.
\end{theorem}

\begin{corollary}\label{uniq}
For $2<q\le p<\infty$ and $0<\alpha\le1$, the $\alpha$-snowflake of
$L_q$ embeds bi-Lipschitzly into $L_p$ if and only if $\alpha=q/p$.
\end{corollary}
\begin{proof}
Disjoint unit interval indicators span an isometric copy of $\ell_q$
after closure, so Theorem~\ref{main} excludes $\alpha<q/p$.
When $q<p$, Naor \cite[Theorem~3]{Naor} proved that the maximum
exponent is $q/p$. The isometric embedding at this endpoint is due
to Mendel and Naor \cite[Remark~5.10]{MN}. For clarity,
with Lebesgue measure and $s,t\in\R$, $t\ne0$, use
\[
 K=\int_{\R}\frac{|1-e^{it}|^p}{|t|^{1+q}}\,dt,\qquad
 Tf(s,t)=K^{-1/p}\frac{1-e^{itf(s)}}{|t|^{(1+q)/p}} .
\]
Here $0<K<\infty$ since $0<q<p$ and
$|1-e^{it}|\le\min\{2,|t|\}$. For each $s$, substitution in the
$t$ integral gives
\[
 \int_{\R}|Tf(s,t)-Tg(s,t)|^p\,dt=|f(s)-g(s)|^q,
\]
with both sides zero when $f(s)=g(s)$. Integrating in $s$ proves
the isometry, and taking $g=0$ gives membership in $L_p$.
Replace each complex value $z$ by the real function
$u\mapsto c_p\operatorname{Re}(e^{iu}z)$ on $[0,2\pi)$, where
$c_p^{-p}=\int_0^{2\pi}|\cos u|^p\,du$. This real-linear map
preserves norms by rotation invariance. The product space
$\R^2\times[0,2\pi)$ is measure isomorphic modulo null sets to the
line. Indeed, $(s,t,u)\mapsto(s,2\pi t,u/(2\pi))$ preserves volume.
Match the resulting unit cubes bijectively with unit intervals and
interlace the three sequences of binary digits on each cube.
The inverse splits the digits, and the cylinder probabilities agree.
For both maps the ambiguous expansions form null sets.
For $q=p$, the identity realizes $\alpha=1$.
The convention $L_s([0,1])$ in \cite{NS} gives the same result.
Indeed, writing $\psi(t)=\tan(\pi(t-1/2))$ for $0<t<1$, substitution
shows that $f\mapsto(\psi')^{1/s}f\circ\psi$ is an onto linear
isometry from $L_s(\R)$ to $L_s([0,1])$.
\end{proof}

We first prove the equal-exponent case directly on a finite grid.
It already yields the Banach space example, independently of the
maximum-exponent theorem. The general case uses one further estimate
for independent random variables.

\begin{theorem}\label{thm}
Let $2<p<\infty$, $0<\alpha<1$, and $n\ge 1$ be an integer. Set
\[
 \beta=\frac{1}{2+\alpha(p-2)},\qquad m=\lceil n^\beta\rceil,\qquad
 G=\{0,1,\ldots,2m\}^{2n}\subset\ell_p^{2n}.
\]
For every measure space $(\Omega,\mu)$, if $F:G\to L_p(\Omega,\mu;\R)$
satisfies
\begin{equation}\label{dist}
 \norm{u-v}_p^\alpha\le \norm{F(u)-F(v)}_p
                  \le D\norm{u-v}_p^\alpha\qquad(u,v\in G),
\end{equation}
then
\[
 D\ge c_{p,\alpha}\,n^{\alpha(\beta-1/p)}
 =c_{p,\alpha}\,n^{\frac{\alpha(1-\alpha)(p-2)}{p(2+\alpha(p-2))}},
\]
where $c_{p,\alpha}>0$ depends only on $p$ and $\alpha$.
\end{theorem}

Here and below a positive scaling factor in front of both bounds in
\eqref{dist} can be removed by rescaling $F$. Since $\beta>1/p$, the
distortion tends to infinity with $n$.

\begin{corollary}\label{cor}
For $2<p<\infty$ no strict snowflake of real $\ell_p$ embeds
bi-Lipschitzly into a real $L_p$ space. In particular, both $\ell_p$
and $L_p(\R)$ fail to contain bi-Lipschitz copies of their own strict
snowflakes.
\end{corollary}
\begin{proof}
All the grids of Theorem~\ref{thm} lie isometrically in $\ell_p$ by zero
padding. An embedding would restrict to maps of the grids with a common
distortion bound. The counting measure on the positive integers gives
$\ell_p$ as a target, and the indicators of pairwise disjoint unit
intervals in $\R$ span an isometric copy of $\ell_p$ after closure.
\end{proof}

In particular one can fix $X=\ell_4(\mathbb N;\R)$, with
$\norm{x}_4=(\sum_k |x_k|^4)^{1/4}$, and $\alpha=1/2$. The distortion
bound in this case is $c n^{1/24}$. For clarity, Minkowski's inequality
gives the triangle inequality for this norm, and the unit vectors are
linearly independent. A Cauchy sequence has coordinatewise limits.
Every finite partial sum of fourth powers of the differences from a
sufficiently late term to the limit is bounded by the fourth power of
the corresponding Cauchy tolerance, by passage to the limit in a finite
sum. Taking the supremum over the partial sums gives convergence in
$\ell_4$ and membership of the limit in $\ell_4$. Thus this is a fixed
infinite-dimensional real Banach space.

\section{A torus inequality}

In this section $m,n$ are arbitrary positive integers. Put
$\T=(\Z/(4m)\Z)^n$, write $e_j$ for the $j$th unit vector, and use
uniform probability on $\T$ and on $\{-1,1\}^n$. For a function
$f:\T\to L_p(\Omega,\mu;\R)$ define
\[
 h_j(x)=\E_\eps f(x+\eps-\eps_j e_j), \qquad 1\le j\le n.
\]
Only the other $n-1$ coordinates are moved. The dependence on $j$ is
important for the identity \eqref{sign} below. At a common center,
all these directional differences become first-order coefficients
of a single function on the sign cube. This lets us bound the sum
over the directions before integrating on the target measure space.

\begin{lemma}\label{lem}
Suppose $2<p<\infty$ and, for all $x\in\T$ and $\eps\in\{-1,1\}^n$,
\[
 \norm{f(x)}_p\le H,\qquad
 \norm{f(x+\eps)-f(x)}_p\le R.
\]
Then
\begin{equation}\label{torus}
 \sum_{j=1}^n\E_x\norm{h_j(x+2m e_j)-h_j(x)}_p^p
 \le C_p\,m^2 H^{p-2}R^2,\qquad C_p=p^2 2^{2p-4}.
\end{equation}
\end{lemma}

\begin{proof}
Use the scalar Mazur map $M(t)=\operatorname{sgn}(t)|t|^{p/2}$, with
$M(0)=0$, applied pointwise to map $L_p$ into $L_2$. For real $s,t$,
\begin{equation}\label{mazur}
 |s-t|^p\le 2^{p-2}|M(s)-M(t)|^2.
\end{equation}
For equal signs use $(a+b)^{p/2}\ge a^{p/2}+b^{p/2}$ on nonnegative
arguments. For opposite signs use convexity at the midpoint of
$|s|$ and $|t|$.

Fix $x$. Choose representatives of the finitely many values of $f$
and work pointwise on $\Omega$. Write
\[
 a=\E_\eps f(x+\eps),\qquad
 b_j=\E_\eps \eps_j f(x+\eps),\qquad
 U=(\E_\eps |f(x+\eps)|^p)^{1/p}.
\]
Conditioning on the sign $\eps_j$ gives
\begin{equation}\label{sign}
 h_j(x+e_j)=a+b_j,\qquad h_j(x-e_j)=a-b_j.
\end{equation}
Since $\E_\eps\eps_j=0$, $b_j$ is also the coefficient of $\eps_j$
in $f(x+\eps)-f(x)$. The functions $\eps\mapsto\eps_j$ are
orthonormal. Hence
\begin{equation}\label{bessel}
 \sum_j |b_j|^2\le \E_\eps |f(x+\eps)-f(x)|^2 =: V^2.
\end{equation}
Indeed, subtract $\sum_j b_j\eps_j$ from $f(x+\eps)-f(x)$ and expand
the nonnegative mean square.

Both $|a|$ and each $|b_j|$ are at most $U$. The derivative of $M$
has magnitude $(p/2)|t|^{p/2-1}$, including at zero. By the mean value
theorem on $[-2U,2U]$ and \eqref{sign}--\eqref{bessel},
\[
 \sum_j |M(h_j(x+e_j))-M(h_j(x-e_j))|^2
 \le p^2(2U)^{p-2}\sum_j |b_j|^2
 \le p^2 2^{p-2}U^{p-2} V^2 .
\]
Finite averaging and Jensen's inequality give
\[
 \int U^p\,d\mu\le H^p,\qquad
 \int V^p\,d\mu\le\E_\eps\norm{f(x+\eps)-f(x)}_p^p\le R^p.
\]
Integrating and applying H\"older's inequality with exponents
$p/(p-2)$ and $p/2$ yields, with $g_j=M\circ h_j$,
\begin{equation}\label{short}
 \sum_j\norm{g_j(x+e_j)-g_j(x-e_j)}_2^2
 \le p^2 2^{p-2} H^{p-2}R^2 .
\end{equation}

For each $j$ telescope $g_j(x+2m e_j)-g_j(x)$ over the $m$ successive
steps of length two. The squared norm of the sum is at most $m$ times
the sum of the squared norms. Averaging over $x$, each step has the
same mean square by translation invariance, so
\[
 \E_x\norm{g_j(x+2m e_j)-g_j(x)}_2^2
 \le m^2\E_x\norm{g_j(x+e_j)-g_j(x-e_j)}_2^2.
\]
Apply \eqref{mazur} to the long increments, integrate, sum over $j$,
and use \eqref{short} to obtain \eqref{torus}.
\end{proof}

\section{Proof of the finite obstruction}

Write $\rho$ for shortest-path distance on the cycle $\Z/(4m)\Z$,
and set
\[
 P(t)=(\rho(t,0),\rho(t,m)),\qquad
 \Phi(x)=(P(x_1),\ldots,P(x_n))\in G .
\]
Each scalar coordinate of $P$ changes by at most one per cycle edge.
Moreover $\rho(t+2m,s)=2m-\rho(t,s)$, so
$\norm{P(t+2m)-P(t)}_\infty\ge m$: the larger of
$|\rho(t,0)-m|$ and $|\rho(t,m)-m|$ is at least $m/2$.
Indeed, these absolute values are the distances to the two sets
$\{m,3m\}$ and $\{0,2m\}$, respectively, whose mutual distance is $m$.

Let $F$ satisfy \eqref{dist} and put $f(x)=F(\Phi(x))-F(\Phi(0))$.
The diameter bound for $G$ and the edge bounds give the hypotheses
of Lemma~\ref{lem} with
\[
 R=D(2n)^{\alpha/p},\qquad H=(2m)^\alpha R .
\]
In fact $\norm{f(x+z)-f(x)}_p\le R$ whenever $z\in\{-1,0,1\}^n$.
Consequently $\norm{h_j(x)-f(x)}_p\le R$ for every $j,x$. At the same
time \eqref{dist} gives $\norm{f(x+2m e_j)-f(x)}_p\ge m^\alpha$.
The triangle inequality now gives
\[
 \norm{h_j(x+2m e_j)-h_j(x)}_p\ge m^\alpha-2R.
\]

If $R\ge m^\alpha/4$, then $D\ge 2^{-\alpha/p} n^{\alpha(\beta-1/p)}/4$.
Otherwise \eqref{torus} gives
\[
 n\,2^{-p}m^{\alpha p}
 \le C_p\,m^2(2m)^{\alpha(p-2)}D^p(2n)^\alpha .
\]
Thus $D^p\ge c'_{p,\alpha}n^{1-\alpha}m^{-2(1-\alpha)}$
for some $c'_{p,\alpha}>0$. Now $m\le 2 n^\beta$ and
\[
 (1-\alpha)(1-2\beta)=\alpha(p\beta-1).
\]
Taking $p$th roots proves the required bound in the second case as
well. \hfill$\square$

\section{Sparse half-turns}

The diameter estimate in Section~3 grows with the number of
coordinates. To avoid this loss for $q<p$, we split the map into
its average under random half-turns and a remainder. The expected
number of half-turns stays fixed as $n$ grows, so the remainder
has bounded radius. We control the average by the following
inequality, whose constant is uniform in the input probabilities.

\begin{lemma}\label{projection}
If $Y$ takes values in a real $L_p$ space, $2\le p<\infty$, and is a function
of independent finite-valued random variables $\xi_1,\ldots,\xi_n$,
then
\[
 \sum_j \E\norm{\E[Y\mid \xi_j]-\E Y}_p^p
 \le 2^{p-1}\E\norm{Y}_p^p.
\]
\end{lemma}
\begin{proof}
Set $M_j=\E[Y\mid \xi_1,\ldots,\xi_j]$, with $M_0=\E Y$.
Independence gives
$\E[M_j-M_{j-1}\mid \xi_j]=\E[Y\mid \xi_j]-\E Y$.
For reals $u,v$,
\[
 \left|\frac{u+v}{2}\right|^p+\left|\frac{u-v}{2}\right|^p
 \le\left(\frac{u^2+v^2}{2}\right)^{p/2}
 \le\frac{|u|^p+|v|^p}{2}.
\]
Integrate this inequality for $u=M_j$, $v=M_{j-1}$. After expectation,
the first term on the left is at least $\E\norm{M_{j-1}}_p^p$ by
conditional Jensen. Thus
\[
 \E\norm{M_j-M_{j-1}}_p^p\le
 2^{p-1}(\E\norm{M_j}_p^p-\E\norm{M_{j-1}}_p^p).
\]
Sum and apply conditional Jensen to the differences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose that $A:\ell_q\to L_p(\Omega,\mu;\R)$ satisfies
\[
 \norm{u-v}_q^\alpha\le\norm{A(u)-A(v)}_p\le D\norm{u-v}_q^\alpha
 \qquad (u,v\in\ell_q)
\]
for fixed $D<\infty$ after rescaling. Put $r=\alpha p/q<1$.
For positive integers $n,m$ write $\T=(\Z/(4m)\Z)^n$ and $\tau_j x=x+2m e_j$.
For cycle distance $\rho$ on $\Z/(4m)\Z$ put
\[
 P(t)=m^{-1}(\rho(t,0),\rho(t,m)),\qquad
 f(x)=A((P(x_1),\ldots,P(x_n),0,\ldots)).
\]
Each scalar changes by at most $1/m$ along one edge. A half-turn
changes the pair by at least one in the maximum norm, since the
absolute changes are $2/m$ times the distances to $\{0,2m\}$ and
$\{m,3m\}$ in some order. Thus
\begin{equation}\label{local}
 \norm{f(\tau_j x)-f(x)}_p\ge1,\qquad
 \norm{f(x+z)-f(x)}_p\le B:=D\big((2n)^{1/q}/m\big)^\alpha
\end{equation}
for $z\in\{-1,0,1\}^n$.

Fix an integer $k\ge1$, take $n>2k$, and let the $\xi_j$ be independent
bits with probability $\delta=k/n$ of one. Write
$\tau_\xi x=x+2m\sum_j \xi_j e_j$ and define
\[
 u(x)=\E_\xi f(\tau_\xi x),\qquad g=f-u.
\]
For fixed $x$ let $Y=f(\tau_\xi x)-f(x)$. A simultaneous half-turn
on $s$ axes changes at most $2s$ input entries by at most two each.
By concavity of $t^r$,
\begin{equation}\label{radius}
 \norm{g(x)}_p^p\le\E\norm{Y}_p^p
 \le D^p 2^{\alpha p+r}\E\bigg[\Big(\sum_j\xi_j\Big)^r\bigg]
 \le D^p 2^{\alpha p+r}k^r=:H^p.
\end{equation}

Write $a_b=\E[f(\tau_\xi x)\mid \xi_j=b]$ for $b=0,1$ at fixed $j,x$.
The other bits have the same law under either conditioning.
Since the half-turns commute and square to the identity, replacing
$x$ by $\tau_j x$ swaps $a_0$ and $a_1$. Therefore
\[
 u(\tau_j x)-u(x)=(1-2\delta)(a_1-a_0),\qquad
 \E[Y\mid\xi_j]-\E Y=(\xi_j-\delta)(a_1-a_0).
\]
Since $\E|\xi_j-\delta|^p\ge\delta(1-\delta)^p\ge2^{-p}\delta$,
Lemma~\ref{projection} and \eqref{radius} give
\begin{equation}\label{low}
 \sum_j\norm{u(\tau_j x)-u(x)}_p^p
 \le 2^{2p-1}\delta^{-1} H^p
 = 2^{2p-1+\alpha p+r}D^p n k^{r-1}.
\end{equation}

Translations commute with averaging over half-turns, so
$\norm{g(x+z)-g(x)}_p\le2B$ for the steps in \eqref{local}.
Let $g_j(x)=\E_\eps g(x+\eps-\eps_j e_j)$ denote the directional
averages of Section~2 applied to $g$. Thus
$\norm{g_j(x)-g(x)}_p\le2B$. Using \eqref{local} and
$f=u+g$, the triangle inequality gives
\[
 1\le \norm{u(\tau_j x)-u(x)}_p+
      \norm{g_j(\tau_j x)-g_j(x)}_p+4B.
\]
Take the $L_p$ norm over uniform $(x,j)$, and apply \eqref{low}
and \eqref{torus} with $R=2B$ to obtain
\[
 1\le (2^{2p-1+\alpha p+r}D^p k^{r-1})^{1/p}
      +\big(C_p m^2 H^{p-2}(2B)^2/n\big)^{1/p}+4B .
\]
First choose $k$ large enough to make the first term less than $1/3$.
Then take $m=\lceil c n^{1/q}\rceil$ with fixed $c$ sufficiently large
to make $4B<1/3$. Finally let $n$ tend to infinity. The bound $H$
is fixed, $B$ is bounded and $m^2/n\to0$ since $q>2$, a contradiction.
At the endpoint $\alpha=q/p$, $r=1$ and increasing $k$ no longer
decreases the first term.
\end{proof}

\section*{Scope of the Lean formalization}

The accompanying Lean~4 project proves the existence assertion of
Naor and Eskenazis in full. The theorem \texttt{Snow.answer} fixes
$X=\ell_4(\mathbb N;\R)$ and $\alpha=1/2$, proves completeness and
infinite dimensionality, and quantifies over every finite $D\ge1$
and every map $X\to X$. The theorem \texttt{Snow.exists\_snowflake}
packages this witness in existential form.

The code uses a variant of Sections~2 and~3. Each cycle traverses the
boundary of a square of side $m$. Boolean steps in $\{0,1\}^n$
give adjacent endpoints in the averaging identity, so a half-turn
takes $2m$ unit steps. A common finite set of target coordinates
retains at least half the fourth power of each pairwise distance
among the finitely many images. With $n=L^8$ and $m=L^3$, the
formal estimate forces $L\le524800D^4$ for every positive integer $L$,
which is impossible. The general exponent statements, the grid rate
of Theorem~\ref{thm} and the sparse half-turn argument are proved
on paper only.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript, wrote the Lean code and performed internal AI reviews.
No independent human peer review is claimed.


\begin{thebibliography}{9}
\bibitem{E} A. Eskenazis,
\emph{Average distortion embeddings, nonlinear spectral gaps, and
a metric John theorem (after Assaf Naor)}, S\'eminaire Bourbaki,
Exp.\ 1188, January 2022,
\href{https://www.bourbaki.fr/TEXTES/Exp1188-Eskenazis.pdf}{p.~12}.
\bibitem{MN} M. Mendel and A. Naor,
\emph{Euclidean quotients of finite metric spaces},
Adv. Math. \textbf{189} (2004), 451--494.
\href{https://arxiv.org/pdf/math/0406349}{arXiv:math/0406349, pp.~29--30}.
\bibitem{N} A. Naor, \emph{An average John theorem},
Geom.\ Topol.\ \textbf{25} (2021), 1631--1717.
\href{https://arxiv.org/pdf/1905.01280v2}{arXiv:1905.01280v2, p.~29}.
\bibitem{Naor} A. Naor,
\emph{Discrete Riesz transforms and sharp metric $X_p$ inequalities},
Ann. of Math. (2) \textbf{184} (2016), 991--1016.
\href{https://annals.math.princeton.edu/2016/184-3/p09}{Theorem~3, p.~993}.
\bibitem{NS} A. Naor and G. Schechtman, \emph{Metric $X_p$ inequalities},
Forum Math.\ Pi \textbf{4} (2016), e3.
\href{https://doi.org/10.1017/fmp.2016.1}{doi:10.1017/fmp.2016.1}.
\end{thebibliography}
\end{document}